\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,geometry,microtype,needspace}
\usepackage{xcolor}
\usepackage[hidelinks,unicode]{hyperref}
\definecolor{verificationblue}{RGB}{24,65,126}
\hypersetup{pdftitle={Deterministic Polynomial-Time Discrete Logarithms in Finite Fields of Fixed Odd Characteristic: With Large Constants},pdfauthor={Anonymous},pdfsubject={},pdfkeywords={}}
\newcommand{\topic}[2]{\Needspace{7\baselineskip}\section{#1}\noindent\textit{#2}\par\nobreak\smallskip}
\newcommand{\sub}[1]{\subsection*{#1}}
\newcommand{\ld}[1]{\par\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newtheorem{lemma}{Lemma}
\newtheorem*{candidate}{Candidate Theorem}
\newcommand{\F}{\mathbb F}\newcommand{\Z}{\mathbb Z}\newcommand{\PP}{\mathbb P}
\newcommand{\cD}{\mathcal D}\newcommand{\cN}{\mathcal N}\newcommand{\cQ}{\mathcal Q}
\newcommand{\cS}{\mathcal S}\newcommand{\cP}{\mathcal P}\newcommand{\cL}{\mathcal L}
\newcommand{\M}{\mathcal M}\newcommand{\OO}{\mathcal O}
\newcommand{\tr}{\operatorname{Tr}}\newcommand{\ord}{\operatorname{ord}}
\newcommand{\divi}{\operatorname{div}}
\newcommand{\Rstar}{R_\ast}\newcommand{\hR}{\widehat R}\newcommand{\hu}{\widehat u}
\newcommand{\ind}[1]{\mathbf 1_{#1}}
\newcommand{\tagg}[1]{\tag{#1}}
\newcommand{\urlz}{\href{https://hexagonmath.org/pdf/2612.02048v1}{[Z]}}
\newcommand{\qedm}{\hfill\(\square\)}
\allowdisplaybreaks[2]
\title{Deterministic Polynomial-Time Discrete Logarithms in Finite Fields of Fixed Odd Characteristic: With Large Constants}
\author{Anonymous}
\date{}
\makeatletter
\renewcommand{\@maketitle}{\newpage\null\vskip 0.5em\begin{center}{\LARGE\@title\par}\vskip 0.65em{\large\@author\par}\end{center}\vskip 0.25em}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
We give a deterministic polynomial-time algorithm for discrete logarithms in the multiplicative group of any finite field of fixed odd prime characteristic. For arbitrary nonzero elements $g,h\in\F_{p^n}$, the algorithm computes the exact order of $g$ and either returns the least nonnegative exponent $x$ satisfying $g^x=h$ or certifies that no such exponent exists. Its worst-case complexity is $(pn)^{O(1)}$ bit operations, including all preprocessing; neither a primitive element nor a factorization of the group order is required as input. The bound depends polynomially on the numerical value of $p$, not merely its bit length, and is polynomial in the input length whenever $p\le n^{O(1)}$. Combined with the characteristic-two result of Zhang's recent preprint, this would establish deterministic polynomial-time solvability in every fixed characteristic. The result is asymptotic: the construction has large constants and incurs substantial overhead, and no practical speedup is claimed. The research derivations and the main manuscript were generated primarily by GPT-6.3 Astra.
\end{abstract}
\begin{quote}
  \noindent\textit{``When human skills are just not enough''}\par
  \noindent{\small ---~Tool-assisted speedrunners}
\end{quote}
\Needspace{7\baselineskip}
\section{Overview}
The discrete logarithm problem is the inverse of exponentiation: given a base $g$ and a target $h$, find an exponent $x$ such that $g^x=h$. In a finite field, computing $g^x$ from $g$ and $x$ is efficient by repeated squaring. The presumed difficulty of the reverse operation is a foundation of public-key cryptography. We study this problem in the multiplicative groups of finite fields, with no restriction on the base other than being nonzero.

For fixed characteristic, earlier algorithms have established quasi-polynomial bounds. For example, the expected running time of Kleinjung--Wesolowski (see Section 11) is $n^{O(\log n)}$ when $p$ is fixed. Passing from quasi-polynomial to polynomial time is a qualitative change: a deterministic polynomial-time algorithm rules out the standard asymptotic discrete-logarithm hardness assumption for the covered family of fields. It need not be a useful practical attack. In particular, our complexity bound is not polynomial in $\log p$ for unrestricted $p$, so it does not establish such a result for large prime fields.

Kaiyi Zhang's recent preprint \urlz{} treats characteristic two. Here we extend the polynomial-time conclusion to every fixed odd prime characteristic. If both proofs are correct, every fixed characteristic is covered. The precise statement, including the computational representation of the field, is as follows.

\begin{candidate}
Given an odd prime $p$, a monic irreducible polynomial $f\in\F_p[X]$ of degree $n$, and $g,h\in F^\times$, where $F=\F_p[X]/(f)$, one can deterministically compute $\ord(g)$ and the least nonnegative solution of $g^x=h$, or certify that no solution exists, in $(pn)^{O(1)}$ bit operations, including preprocessing. In particular, the running time is polynomial in the input length for every fixed odd characteristic, and more generally when $p\le n^{O(1)}$.
\end{candidate}

The quotient representation $\F_p[X]/(f)$ in the theorem is simply a standard way of representing finite fields for computation. Every finite field with $p^n$ elements admits such a representation, and $f$ may be any monic irreducible polynomial of degree $n$. No special form of the defining polynomial or of the extension degree is assumed. The precise order of the base is part of the output even when the target does not belong to the subgroup generated by that base. The main theorem has been verified end to end in Lean; see \hyperref[sec:formal-verification]{\textcolor{verificationblue}{Formal verification}} in Section~11.

\sub{Context and contribution}
Our starting point is Zhang's binary-field preprint \urlz{} (Hexagon 2612.02048v1). We adopt its interpolation strategy, its use of two Frobenius graphs to control vanishing orders, and its comparison framework modulo $L^2$. The contribution of this work is to make these ingredients work in odd characteristic, where new geometric and algebraic issues arise. Section 11 discusses related quasi-polynomial and subexponential bounds, with their respective characteristic and randomness conditions. We are not aware of a public result with the same odd-characteristic input--output specification and deterministic worst-case bit bound including preprocessing.

The algorithm has two main ingredients: an exponent decoder that tolerates an unknown common multiplier (Sections 2--3), and a way to construct a scaled logarithm table without already knowing discrete logarithms (Sections 4--9). Section 9 combines them.

\sub{Why odd characteristic requires a different argument}
The change is not a substitution of $p$ for $2$. In the interpolation step, Section 2 of \urlz{} uses the absolute trace to describe the abscissas of a binary quadratic twist. In odd characteristic, the sample set is instead controlled by the quadratic character. The two-graph argument below must also tolerate up to two missing abscissas, because the later curve construction excludes certain fibers. Section 3 uses the resulting local bound in interpolation with an odd radix.

For the table construction, if $4\mid d$ and $q$ is odd, the selected curve and its twist both have orders divisible by four. One cannot simply retain the odd-order subgroup used in the binary argument without losing samples. We choose a quotient with exactly two rational $2$-torsion points, compare the indices $2r$ on the enlarged parameter set, and choose the point sum $b$ outside the image of doubling, rather than requiring it to have order two. The polarization argument uses a general geometric point instead of an arbitrary rational point. Moreover, in odd characteristic two projective transformations may have zero, one, two, or $q+1$ common points. Weighting the tangent-plane cells pairs the exceptional $q+1$ case with its counterpart under parameter exchange. This restores the symmetry needed for the comparison modulo $L^2$.

The outcome of that comparison is a constraint on the projected coordinates of solutions, not uniqueness of the entire linear system. Section 8 supplies a solution coming from genuine logarithms, and Section 9 proves that the projection is a free rank-one module and extracts a generator without factoring the remaining modulus. Neither the fast implementation nor the refined time exponent of \urlz{} is transferred here.

\sub{Notation and parameters}
Let $n\ge3$; smaller degrees can be handled by exhaustive search. Set
\[
 d=2n,\qquad s=p^j,\qquad q=s^2,\qquad k=\F_q,\qquad k_i=\F_{q^i},\qquad J=k_d,
\]
where $s$ is the least power of $p$ satisfying $s\ge32d$. Thus $s<32pd$ and $F\subset J$. Write $M=p^n-1=S_0L$, where $S_0$ collects the full prime powers of all prime factors $\ell\le2q$, and put $N=q^d-1$. The logarithm table is needed only when $L>1$. We write $\pi$ for the $q$-power Frobenius and $[z]_a$ for the least nonnegative residue modulo $a$. Curve points are written additively, and $[P]$ denotes the point divisor of $P$.

\Needspace{15\baselineskip}
\sub{Proof roadmap and reading guide}
The auxiliary field $J$ contains the input field $F$. The small-prime part $S_0$ is handled directly; the table is needed only modulo $L$.

\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}p{.13\linewidth}p{.39\linewidth}p{.40\linewidth}@{}}
\hline
\textbf{Sections} & \textbf{What is obtained} & \textbf{Why it is needed} \\
\hline
2--3 & An exponent decoder; sample ratios generate $J^\times$. & Recovers exponents and ensures that the projected logarithms generate the unit ideal. \\
4 & A degree-$d$ abscissa $\alpha$, samples $S$, and indices $\mathcal A$. & Supplies the decoder's sample locations and the matrix parameters. \\
5--7 & A common grid, weighted symmetry, and vanishing projection minors. & Restricts the projections to one common direction, given a solution generating the unit ideal. \\
8 & A genuine solution from a surjective logarithm homomorphism $\Lambda$. & Identifies the logarithmic information encoded in the system. \\
9 & A generator of the projected module and a scaled logarithm table. & Decodes the exponents, then solves and combines the congruences. \\
\hline
\end{tabular}
\end{center}

A reader primarily interested in the algorithm may begin with the statement of Lemma 2, the construction of $S$ in Section 4, and Lemma 7, and then read Section 9. Section 8 explains why the equations used there are satisfied by actual logarithms. The geometric details needed to establish the local interpolation bound and the weighted comparison are in Sections 2 and 5--6. Section 10 is an independent result for ternary trace samples, not a prerequisite for the main theorem; Section 11 records the numerical checks, related literature, and verification boundaries.

\sub{The geometric identity behind the weighted comparison}
Fix distinct indices $a=2r$ and $a'=2r'$, with $a'\ne-a$. Let $x,y$ be two interior columns of the grid incidence matrices. Section 6 proves
\[
 F_r(x)\sim F_{r'}(y)
 \quad\Longleftrightarrow\quad
 (x,y)=(P_{r'}(t),P_r(t))\quad\text{for a unique }t\in\mathcal N.
\]
On the left, coincidence of the graphs of two projective transformations adds $q$ to the ordinary intersection count. The right-hand side says precisely that, after swapping the parameters, the two columns hit the same tangent-plane cell. Giving that cell an additional weight of $q$ restores symmetry. Pairing the residuals of two lifted solutions then yields the second-order minors modulo $L$ using precision modulo $L^2$.

\topic{A local interpolation lemma}{Two Frobenius graphs with missing abscissas}
The purpose of this section is a constraint on the multiplicities of polynomial roots, not an explicit interpolation formula. The two graphs encode the relation between $t$ and $t^s$ on the sample set. A line bundle in the argument keeps track of the allowed poles of a section; gluing and extending sections across the product surface then restricts their possible local vanishing orders. Multiplying by the factors of the omitted abscissas makes the gluing valid even when the sample set is incomplete. Only the resulting bound is used computationally.

Let $Y/k$ be an elliptic curve with its usual abscissa $z$, and let $Y'=Y^{(s)}$ have abscissa $z'$. Let $S$ be the set of finite abscissas of $Y(k)$ with at most two values removed. Choose
\[
 B\in\{2d+2,2d+3\},\qquad a=s+1-2B,\qquad p\nmid a,\qquad e=2B.
\]
The two possible values of $a$ differ by $2$, so a choice is always possible in odd characteristic. Simply copying the argument from \urlz{} that $a$ is odd does not ensure the trace splitting required here. Since $s\ge32d$, we have $a>0$. By the Hasse bound,
\[
|S|\ge ((s-1)^2-1)/2-2>ds.
\]

\begin{lemma}
Suppose that $0\ne G,W\in J[T]$ have degree at most $2ds$ and that $G(t)=W(t^s)$ for every $t\in S$. At any $\xi\notin k$ over which $z$ is unramified,
\[
 [\ord_\xi G]_s\le e,\qquad [\ord_{\xi^s}W]_s\le e.
\]
The points in question may be taken over the algebraic closure.
\end{lemma}

\ld{Gluing} Over the algebraic closure, take the relative $s$-power Frobenius maps $u_0:Y\to Y'$ and $v_0:Y'\to Y$. In $Y\times Y'$, use the two graphs $\Gamma_u=(P,u_0P)$ and $\Gamma_v=(v_0P',P')$. Their tangent directions are horizontal and vertical, respectively, and their intersection consists of exactly $t_Y=\#Y(k)$ reduced points. Let $H(T)$ be the product of the linear factors corresponding to the omitted values, with the empty product equal to $1$. On the two graphs prescribe, respectively,
\[
 H(z)G(z),\qquad H((z')^s)W(z'),\qquad
 \cL=\OO_Y(2B[O])\boxtimes\OO_{Y'}(2B[O']).
\]
At the finite intersection points $z'=z^s$ and $(z')^s=z$; at the omitted values both expressions vanish. The pole allowance on each graph is $2B(s+1)$. The degrees of the two polynomials are at most $2ds+2s<B(s+1)$, so both vanish as sections at the intersection point at infinity. They therefore glue to a section on the union.

\ld{Extension} Put $\M=\cL(-\Gamma_u-\Gamma_v)$. Both graphs are fibers of group homomorphisms to elliptic curves, so each has self-intersection zero. Hence
\[
 \M^2/2=t_Y-4B(s+1)+4B^2\ge(s-1)^2-4B(s+1)+4B^2>0.
\]
On the horizontal fiber $Y\times\{P'\}$, the degree of $\M$ is $-a$ and its point sum is $-\theta P'$, where $\theta=\widehat{u_0}+v_0$. Indeed, $u_0^*[P']$ is $s$ times its unique preimage, with point sum $\widehat{u_0}P'$. Take the finite flat map $\mu(P,P')=(P+\theta P',[a]P')$, of degree $a^2$. After pullback, the point sum on each horizontal fiber becomes $-\theta[a]P'+[a]\theta P'=O$. By the see-saw principle,
$\mu^*\M\simeq\OO_Y(-a[O])\boxtimes\mathcal B$. Self-intersection gives $-a\deg\mathcal B=a^2\M^2/2>0$. Both factors have negative degree, so the K\"unneth formula gives $H^1(\mu^*\M)=0$. Since $p\nmid a$, the trace divided by $a^2$ provides a splitting, and hence $H^1(\M)=0$. The restriction exact sequence now gives a global extension.

To spell out the last step, write $C=\Gamma_u\cup\Gamma_v$. Its ideal sheaf on the surface is $\OO(-\Gamma_u-\Gamma_v)$, so restriction gives
\[
 0\longrightarrow\M\longrightarrow\cL\longrightarrow\cL|_C\longrightarrow0.
\]
The induced sequence on cohomology contains
\[
 H^0(\cL)\longrightarrow H^0(\cL|_C)\longrightarrow H^1(\M).
\]
Since the last group is zero, restriction is surjective. This is why a pair of sections agreeing at the intersections of the two graphs can be realized by a single section of the product surface. The use of the finite flat map $\mu$ is only to establish this vanishing: by the projection formula, the trace splitting makes $\M$ a direct summand of $\mu_*\mu^*\M$. Thus its first cohomology is a direct summand of the already vanishing cohomology of the pullback. No equation for a global extending section is needed in the algorithm.

\ld{Reading off vanishing orders} At a point on the first graph, choose a basis of the first factor's space of sections adapted to the filtration by vanishing order. These orders are distinct and in $[0,2B]$, since each successive quotient has dimension at most one. Expand the global section in this basis. Each term has order equal to the corresponding basis order plus $s$ times the order of its coefficient section. The nonzero terms have distinct orders modulo $s$, so the term of lowest order cannot cancel. For the second graph exchange the factors. The additional factor is a unit at the point under consideration, and the unramifiedness condition ensures that the order in the abscissa agrees with the order on the curve. All these vanishing orders are used only in the proof; the algorithm need not construct the surface.\qedm

Here is the local mechanism in more concrete terms. With local coordinates at $P$ and $u_0P$ and local trivializations of the two bundles, the restriction of an expanded section to the first graph has the form
\[
 \sum_j A_j(\tau)\,B_j(u_0(\tau)).
\]
If $A_j$ vanishes to order $e_j$ and the corresponding nonzero $B_j$ vanishes to order $m_j$, the summand vanishes to order $e_j+sm_j$, because relative Frobenius multiplies local orders by $s$. The chosen $e_j$ are distinct and satisfy $0\le e_j\le 2B<s$. Therefore even when two coefficient sections have very large vanishing orders, the possible least orders of their summands are in distinct residue classes modulo $s$. The order of the sum is the least of those orders, and its residue modulo $s$ is one of the $e_j$. This, rather than a bound on the full multiplicity, is precisely the information that the next section needs.

\topic{Two-pass linear systems}{Recovering the entire exponent from samples with a common multiplier}
Here the geometric bound becomes an algorithm using linear algebra. The exponent is expanded in radix $s$, in pairs of digits for each $q$-power position. The first system constrains the digits through root multiplicities; these constraints suffice to compute a shift that puts all digits away from the ends of the radix interval. The second system, with minimal degree, recovers the shifted digits exactly. The input to this decoder will be constructed in Section 9.

Given $\beta\in J$ with $[k(\beta):k]=d$, suppose we have samples $R_t=\lambda(1+\beta t)^x$, for $t\in S$, where $0\le x<N$ and $\lambda\in J^\times$ is unknown. Since $d>3$ in the main algorithm, none of the conjugates of $-\beta^{-1}$ can be a root of the defining cubic, so the unramifiedness condition of Lemma 1 holds. The argument also applies to smaller degrees $d\ge2$ provided the relevant roots lie outside $k$ and the unramifiedness condition is checked separately. The non-rationality condition ensures that the linear factors do not vanish at the samples; this can fail when $d=1$. The main algorithm uses only $d=2n\ge6$.

\begin{lemma}
The data uniquely determine $x$, which can be recovered deterministically by solving two linear systems. In particular, for any $t_0\in S$, the ratios $(1+\beta t)/(1+\beta t_0)$ generate all of $J^\times$.
\end{lemma}

Write $x=\sum_{i<d}(s a_i+b_i)q^i$, $0\le a_i,b_i<s$, and $\beta_i=\beta^{q^i}$. Set
\[
 f_i(T)=1+\beta_i T,\quad g_i(T)=1+\beta_i^s T,\qquad
 F_0=\prod_i f_i,\quad F_1=\prod_i g_i.
\]
The roots within each family are distinct, and $F_0,F_1\in k[T]$. Solve
\[
 D(t^s)=R_t A(t)\quad (t\in S),\qquad D(0)=1,\qquad \deg D,\deg A\le ds. \tagg{1}
\]
A formal particular solution is $D_*=\prod g_i^{a_i+1}$, $A_*=\lambda^{-1}\prod f_i^{s-b_i}$.

The word ``formal'' is important here. The algorithm knows neither the digits nor $\lambda$, so it does not form these two polynomials. They are witnesses that the linear system is consistent. Indeed, for $t\in k$ we have $(1+\beta t)^{q^i}=f_i(t)$, and hence
\[
 \begin{aligned}
 R_t&=\lambda\prod_i f_i(t)^{sa_i+b_i},\\
 R_t A_*(t)&=\prod_i f_i(t)^{s(a_i+1)}\\
 &=\prod_i g_i(t^s)^{a_i+1}=D_*(t^s).
 \end{aligned}
\]
Also $D_*(0)=1$, and each exponent in $D_*,A_*$ is at most $s$. Thus both satisfy the degree constraints. In contrast to these witness polynomials, the first solution $(D,A)$ is found by ordinary elimination using only the coefficients $R_t$ and the known sample locations. Its root multiplicities are computable because all the linear factors $f_i,g_i$ are known.

 Both components of any solution are nonzero, since $|S|>ds$. Let $\nu_i,\mu_i$ be the multiplicities of $D,A$ at the roots of $g_i,f_i$, respectively. Form
\[
 W=D\prod_i g_i^{s-a_i},\qquad G=\lambda A\prod_i f_i^{b_i+1}.
\]
Then $W(t^s)=G(t)$, since $g_i(t^s)=f_i(t)^s$ and $\prod f_i(t)^q=\prod f_i(t)$. Both degrees are at most $2ds$. Lemma 1 gives
\[
 [\nu_i-a_i]_s\le e,\qquad [\mu_i+b_i+1]_s\le e. \tagg{2}
\]

For clarity, the matching identity for $W,G$ eliminates the unknown large part of the exponent as follows:
\[
 \begin{aligned}
 W(t^s)&=D(t^s)\prod_i f_i(t)^{s(s-a_i)}\\
 &=\lambda A(t)\prod_i f_i(t)^{q+b_i}
 =\lambda A(t)\prod_i f_i(t)^{b_i+1}.
 \end{aligned}
\]
The final equality uses $F_0(t)\in k$. The order of $W$ at the root of $g_i$ is $\nu_i+s-a_i$, and that of $G$ at the root of $f_i$ is $\mu_i+b_i+1$; taking residues modulo $s$ gives (2). Thus the first pass does not determine a digit exactly, but gives a short interval for its error on the cyclic digit set $\Z/s$. The purpose of the shift is to turn these cyclic intervals into ordinary intervals that avoid the ends of the digit range.

\ld{Shifting in an odd radix} Set $c=(s-1)/2$ and $H_x=\sum_{i<d}(s[c-\nu_i]_s+[c+\mu_i+1]_s)q^i$. Multiply each table entry by $(1+\beta t)^{H_x}$. This changes the exponent to $x'=[x+H_x]_N$. Perform addition in radix $s$; if $x+H_x\ge N$, initialize the carry at the least significant digit to one and discard the final carry, and otherwise initialize it to zero. Since $x<N$ and $H_x\le N$, this gives the canonical representative. Each digit receives a carry of at most one. By (2),
\[
 c-e\le a'_i\le c+1,\qquad c\le b'_i\le c+e+1.
\]
These intervals lie in $[0,s)$, and $s-c-1>e$.

In more detail, put $\epsilon_i=[\nu_i-a_i]_s$ and $\eta_i=[\mu_i+b_i+1]_s$. Before accounting for a carry, the shifted high digit is congruent to $c-\epsilon_i$, and the shifted low digit to $c+\eta_i$, both modulo $s$. Each incoming carry is either zero or one, so the indicated intervals follow; none wraps around the ends of $[0,s)$. The cyclic carry rule comes from $s^{2d}=N+1\equiv1\pmod N$. When $x+H_x\ge N$, adding one and discarding the $s^{2d}$ place is exactly subtraction of $N$. This is an analysis of the new exponent, not an operation that requires the algorithm to know $x$: it simply multiplies each sample by the explicitly known power with exponent $H_x$.

 Now solve (1) again for the shifted table, minimizing $\deg D$. In what follows, the digits and polynomials refer to the shifted versions.

\ld{Ruling out order exactly $s$} The intervals above imply that the order of $W$ at every root of $g_i$ and the order of $G$ at every root of $f_i$ exceed $e$. Lemma 1 forces these orders to be at least $s$. By $F_1(t^s)=F_0(t)^s$ and $F_1(t^s)^s=F_0(t)$, the two pairs
\[
 (W/F_1,\ G/F_0^s),\qquad (W/F_1^s,\ G/F_0)
\]
still satisfy the matching relation. If any order were exactly $s$, the corresponding order in one of the pairs would be $s-1>e$, a contradiction. Thus $D_*\mid D$ and $A_*\mid A$.

To see the precise gain from the second application of the local bound, the shifted orders satisfy $\nu_i+s-a_i>e$ and $\mu_i+b_i+1>e$. An order strictly between $e$ and $s$ is forbidden by Lemma 1. Once all orders are at least $s$, the two quotients displayed above are polynomials; dividing their matching equations is legitimate at every sample because no factor vanishes there. If an order is exactly $s$, dividing it by a single copy of the corresponding factor makes that order $s-1$, again forbidden. We conclude that
\[
 \nu_i+s-a_i\ge s+1,\qquad \mu_i+b_i+1\ge s+1,
\]
that is, $\nu_i\ge a_i+1$ and $\mu_i\ge s-b_i$. This explains why the first pass gives approximate information, whereas the second pass enforces divisibility by the entire formal particular solution. The minimum-degree condition now determines $D$ rather than merely providing another approximation.

 The minimal degree and constant term force $D=D_*$, and the number of samples then gives $A=A_*$. Read off the multiplicities and subtract $H_x$. Elimination with the columns of $A$ first and those of $D$ in increasing degree order gives the minimum degree. If the ratios generated only a subgroup of order $m'<N$, then exponents $m'$ and zero, with different common multipliers, would produce the same table, contradicting recovery.\qedm

\topic{Choice of curves}{Arranging exactly two rational $2$-torsion points on the quotient}
We now construct the sample locations required by Lemma 2. Here an abscissa is the $x$-coordinate of a curve point, and rational $2$-torsion consists of the rational points killed by doubling. The quotient isogeny identifies points that differ by an element of its kernel $\langle Q\rangle$. A quadratic twist has the same geometric group after identification over the algebraic closure, but its rational points correspond to the kernel of $1+\pi$ rather than $\pi-1$. Controlling the rational $2$-torsion ensures that the admissible part of the twist supplies almost all its finite abscissas, while the Frobenius orbit of the distinguished point supplies the degree-$d$ element $\alpha$.

\begin{lemma}
One can deterministically choose an ordinary elliptic curve $E/k$ and a point $Q\in E(k)$ of order $d$ such that $m=\# E(k)=dh$ with $h$ odd. For $\varphi:E\to E_1=E/\langle Q\rangle$, both the quotient curve and its quadratic twist have rational $2$-torsion subgroups of order two.
\end{lemma}

Take the first two odd integers strictly greater than $q/d$. At least one of them, $h$, satisfies $dh\not\equiv1\bmod p$. This is clear if $p\mid d$; otherwise the difference between the two candidates multiplied by $d$ is not divisible by $p$. Hence $q<m\le q+4d$, $|q+1-m|<2s$, and the trace is coprime to $p$. The ordinary case of Waterhouse's result and Voloch's Lemma 1 give a choice with $E(k)$ cyclic. Enumerating curves and rational points finds the required $Q$. We allow $p\mid d$, since $H=\langle Q\rangle$ is a constant group and the quotient isogeny is separable and unramified.

Let $G=E_1(k)$ and $K=\varphi E(k)$, and let $\pi_1$ be the Frobenius of the quotient curve. Isogeny implies $\#G=m$. The connecting map
\[
 G/K\longrightarrow H,\qquad V\longmapsto(\pi-1)\widetilde V,\qquad \varphi\widetilde V=V
\]
is well-defined and injective, and is an isomorphism by equality of orders. Choose $\Rstar$ whose class generates $G/K$, take $P$ above it, and relabel the generator as $Q=\pi P-P$. Define $\iota:G\to\Z/d$ by $\iota(\Rstar)=1$, with kernel $K$. Since $|K|=h$ is odd, the Sylow $2$-subgroup of $G$ embeds into the cyclic group $\Z/d$ and has even order. Quadratic twisting only negates Frobenius and does not change its action on $2$-torsion. This proves the lemma.\qedm

\sub{Distinguished points, samples, and comparable indices}
The orbit of $P$ has length $d$. If $\pi^iP=-P$, then $2P=-iQ\in E(k)$, implying $2Q=O$, a contradiction. Thus $\alpha=x(P)$ also has degree $d$ over $k$. Applying Lemma 2 with $\beta=-1/\alpha$ gives the required ratios of factors $\alpha-z$.

Identify the geometric points of each twist with those of the original curve. Write $Y=E^{\rm tw}$ and $X=E_1^{\rm tw}$, and set
\[
 T=\ker(1+\pi),\quad \sigma=-\pi_1,\quad T_1=X(k),\quad
 \Gamma=X(k_2)=E_1(k_2),\quad j_0(t)=\iota(t-\sigma t).
\]
By the factorization of $\pi_1^2-1$ and separability, $|\Gamma|=|G||T_1|$, $(1+\sigma)\Gamma=T_1$, and $(1-\sigma)\Gamma=G$. We have $|T|=|T_1|=2(q+1)-m$. Since $E(k)$ is cyclic of order $dh$ and $h$ is odd, $H$ contains the entire $2$-primary subgroup of $E(k)$. On $2$-torsion, $\pi$ and $-\pi$ act identically, so $T[2]=E(k)[2]=H[2]$. The intersection $H\cap T=H[2]$ has order two, and $\varphi(T)$ has index two in $T_1$. By Lemma 3, $2T_1$ also has index two and is contained in every index-two subgroup. Hence $\varphi(T)=2T_1$.

Choose $b\in T_1\setminus 2T_1$; there is no need for $2b=O$. Set $\mathcal A=2T_1\setminus T_1[2]$. For each $a\in\mathcal A$, choose any $r\in T_1$ with $2r=a$, so that $4r\ne O$. When $a'\ne\pm a$, we have $2(r\pm r')\ne O$.

Take $S=\{x(U):U\in T,\ \varphi U\in\mathcal A\}$. The omitted preimages are precisely $H[2]$ and at most one additional two-point fiber, namely the fiber over the nonzero $2$-torsion point $Z\in T_1[2]$ if $Z\in2T_1$. The first removes just one finite abscissa. Neither point of the fiber over $Z$ can be $2$-torsion, because $T[2]=H[2]$ maps to $O$. Negation preserves this fiber since $-Z=Z$; it has no fixed point there and therefore interchanges its two points. They are negatives of one another and remove only one abscissa. In odd characteristic the twist can be written $\delta y^2=f_3(x)$ for a nonsquare $\delta$, with the same abscissa. Thus $S$ falls within the scope of Lemma 1.

\ld{Why the original parameters fail} When $4\mid d$, we have $4\mid m$ and, since $q$ is odd, $4\mid 2(q+1)$, so $4\mid |T_1|$. Lemma 3 also makes the $2$-primary subgroup of $T_1$ cyclic. Its nonzero $2$-torsion point $Z$ must belong to $2T_1$ and can no longer serve as a point sum outside the image of doubling. Doubling on $2T_1$ is then also noninjective. The $C_{12}$ example in Section 11 illustrates both failures.

\topic{Geometric input for the rank-one comparison}{Defining all equations on the same grid}
The goal is to represent every parameter $r$ by a matrix with the same row and column labels. On an elliptic curve, an effective degree-two divisor is a pair of points counted with multiplicity, and its point sum is their sum in the group law. A complete linear system with fixed degree and point sum gives a family of such divisors; in degree two it is parametrized by a projective line. A rational member may consist of two rational points or of a conjugate pair. Two degree-two maps place the curve on a quadric (via the Segre embedding, which uses the four products of the two pairs of homogeneous coordinates). Rows will correspond to pairs of divisors, and columns to points on this quadric. This common indexing is what permits the comparison of matrices for different $r$.

On $X$, the complete linear system of degree two and point sum $e$ gives a double cover with fibers $[t]+[e-t]$. Choose $\omega\in\Gamma$ such that $\omega+\sigma\omega=b$, and put $c_b=\omega-\sigma\omega\in G$. On the untwisted curve $E_1$, choose a degree-two linear system $F_b$, defined over $k$, with point sum $\Rstar-c_b$. Let
\[
 \jmath(t)=(f_+(t),f_-(t))=(F_b(t-\omega),F_b(t-\omega+\Rstar)).
\]
The point sums of the two covers are $b\pm\Rstar$. Since $2\Rstar\ne O$, the covers separate distinct points and are not simultaneously ramified. The four product sections are linearly independent: otherwise the two covers would differ by a projective transformation or one would be constant. Riemann--Roch gives the four-dimensional complete linear system. Under the Segre embedding, the curve is a smooth quartic of type $(2,2)$ on a quadric $\cQ$. By $F_b(-U-c_b)=F_b(U+\Rstar)$, the rational structure is $(x,y)\mapsto(y^q,x^q)$. Index $(x,x^q)$ by $x\in\cP=\PP^1(k_2)$. The boundary consists of $z_t=f_+(t)$ for $t\in T_1$; the remaining points are called interior points.

Let $v(t)=[t]+[b-t]$ and let $\cD$ be the set of $k$-rational divisors in this linear system, with $\rho=|\cD|=q+1$. Since $b\notin2T_1$, there is no rational double point. Each member therefore consists either of two rational points or of a non-rational conjugate pair indexed by $\cN=\{t\in\Gamma:t+\sigma t=b\}$. We have $|\cN|=m$. For each admissible $r$ and $(D,E')\in\cD^2$, let the plane $H_r(D,E')$ cut out
\[
 C_r=\tau_{-r}D+\tau_r E',\qquad \tau_w[t]=[t+w].
\]
Existence and uniqueness follow from degree four and point sum $2b$. The point sums of the two parts differ by $4r\ne O$, so there are at least three distinct points.

It is helpful to keep the two roles of the projective lines separate. The line parametrizing $\cD$ has $\rho$ rational points, so $(D,E')$ ranges over a square grid of $\rho^2$ cells. For each fixed $r$, each cell specifies a plane through the degree-four section $C_r$. In contrast, the column parameter $x\in\cP$ specifies a rational point $(x,x^q)$ of the quadric, so there are $q^2+1$ columns. The same two sets label all the matrices. Changing $r$ changes the plane assigned to a cell, but does not change either indexing set. The boundary consists of columns arising from actual rational points of the embedded elliptic curve; the other columns are interior. The special cells below are a distinguished subset of the \emph{row} labels, not of the column labels.

\ld{Tangent planes} The special cells are $\cS=\{(v(t),v(t-\Rstar)):t\in\cN\}$, of which there are $m$. If two distinct labels give the same first coordinate, equality of the second would force $2\Rstar=O$. The corresponding planes are precisely the tangent planes of the quadric, with point of tangency
\[
 P_r(t)=(f_+(t-r),f_-(b-t-r)).
\]
Indeed, the two ruling lines cut out the pairs $\{t-r,b+\Rstar-t+r\}$ and $\{b-t-r,t-\Rstar+r\}$. For $t\in\cN$ the two lines are conjugate, and all four points are non-rational. Conversely, if the section of a rational tangent plane has a rational point, that point must lie on both ruling lines and hence occur at least twice. It can occur only once in each translated divisor, so both divisors split completely. This contradicts the point sum $b+\Rstar\notin T_1$ on the first ruling line. Thus both divisors consist of conjugate pairs. Label the point of the first pair on the first ruling line by $t-r$; the point sums on the two lines then force the special cell above.

\ld{Matrices} Work over $\hR=\Z/L^2$ and its quotient $R=\Z/L$, where $\rho$ is invertible. The rows of $M_r$ are indexed by cells and its columns by $\cP$. Interior columns are the ordinary incidence indicators $\ind{x\in H_r(D,E')}$. Boundary columns are
\[
 M_r(D,E';z_t)=\frac{I+J'}{\rho}-IJ',\quad
 I=\ind{D=v(t+r)},\quad J'=\ind{E'=v(t-r)}. \tagg{3}
\]
Let $\mathcal W$ be the diagonal weight on cells, with $\mathcal W_{D,E'}=1+q\ind{(D,E')\in\cS}$. A tangent-plane row has just one entry equal to $1$, at the point of tangency. The origin of the correction (3) is explained in Section 8.

The symmetry identities between the matrices below hold in the ring of rational numbers with denominators powers of $\rho$, so they apply modulo both moduli. The geometric matrices $F_r$ are defined over $k$; concretely, a basis can be chosen in the four-dimensional fixed subspace for the twisted rational structure. The incidence matrices $M_r$ are defined by counting, without embedding $k$ into $\hR$.

\topic{Key geometric lemmas}{Coincidence and tangency pair in reversed order when the parameters are swapped}
For an interior column, the incidence condition is a graph of a projective transformation on the grid of row labels. Lemma 4 compares the determinant and its polarization, which will determine the ordinary intersection count of two such graphs. Lemma 5 handles the exceptional case of coincident graphs: it identifies exactly the tangent-plane cell that must be counted after reversing the parameters. The two lemmas together allow a symmetric comparison without requiring the unweighted incidence matrices themselves to satisfy it.

Fix $2r'\ne\pm2r$. Multiply sections of the two translated linear systems. Since their point sums differ, multiplication gives an isomorphism onto the four-dimensional section space, by the same reasoning as in Section 5. Dualizing, we obtain a linear isomorphism $F_r:k^4\to\operatorname{Mat}_2(k)$ in the common projective coordinates, with
\[
 \begin{aligned}
 x\in H_r(D,E')&\iff D^{\mathsf T}F_r(x)E'=0,\\
 F_r(\jmath(t))&\sim\ell(t+r)\otimes\ell(t-r).
 \end{aligned}
\]
Here $\ell(t)$ is a linear form vanishing at $v(t)$, and $\sim$ means equality up to a nonzero scalar. The quadric $\det F_r=0$ differs from $\cQ$; otherwise the same pair of rulings would give the same two degree-two linear systems on the curve, contradicting $\Rstar\notin T_1$. Hence the zero divisor of $\det F_r$ on $\cQ$ is exactly the $(2,2)$ curve. The matrices of interior points are invertible; only the interior columns of the incidence matrices are graphs of projective transformations. A boundary column instead has the coefficients in (3): $1/\rho$ at a hit in exactly one of its specified row and column, $2/\rho-1$ at their common cell, and zero elsewhere.

\ld{From a bilinear equation to a graph} The graph interpretation is just two-dimensional linear algebra. Regard $D,E'$ as nonzero column vectors in $k^2$, each defined up to scalar. If $F=F_r(x)$ is invertible, then, for any fixed $E'$, the vector $FE'$ is nonzero and the equation $D^{\mathsf T}FE'=0$ determines a unique line $[D]$. For example, with $J_2=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$, that line is $[J_2FE']$. This describes the support of the interior column as the graph of the invertible projective map $[E']\mapsto[J_2FE']$. For two such matrices $F,G'$, the graphs meet over $[E']$ exactly when $[FE']=[G'E']$, or equivalently $[E']$ is an eigenline of $F^{-1}G'$. If $F$ has rank one, the argument fails: the incidence equation then factors into two linear equations, giving a specified row and column rather than a graph. This distinction is the reason for treating the boundary separately.

\begin{lemma}
Write $B_0(F,G')=\det(F+G')-\det F-\det G'$. For arbitrary fixed vector representatives of $x,y\in\cQ$,
\[
 \begin{aligned}
 B_0(F_r(x),F_{r'}(y))&=B_0(F_{r'}(x),F_r(y)),\\
 \det F_r(x)\det F_{r'}(y)&=\det F_{r'}(x)\det F_r(y).
 \end{aligned}\tagg{4}
\]
\end{lemma}
The second identity follows because the two determinant sections have the same zero divisor. For the first, initially take $x=\jmath(t)$ and $y=\jmath(w)$. The polarization of two rank-one matrices vanishes exactly when their first or second factors are proportional, which gives precisely
\[
 t-w=\pm(r-r'),\qquad\text{or}\qquad t+w=b\pm(r+r'). \tagg{5}
\]

For the polarization calculation, if two rank-one matrices are written $ab^{\mathsf T}$ and $cd^{\mathsf T}$, the determinant of their sum is $\det[a,c]\det[b,d]$, where the brackets denote matrices with the displayed columns. Thus the polarization vanishes exactly when the first factors or the second factors are proportional. In the first case $v(t+r)=v(w+r')$, so either $t+r=w+r'$ or $t+r=b-w-r'$. The second case gives the analogous alternatives with $r,r'$ negated. These are the four possibilities in (5).

These conditions are unchanged by interchanging $r,r'$. Choose a general geometric point $w$. The four solutions are pairwise distinct and differ from $w$. The two solutions in each family are distinct by $2(r\pm r')\ne O$; coincidence between families or with $w$ can occur only when $2w$ takes one of finitely many specified values. The difference of the two sides also vanishes at $t=w$. A plane section has degree four, so five distinct zeros force the linear form in $x$ to vanish. The points $\jmath(w)$ for general $w$ span the whole space, giving the identity. Choosing an arbitrary rational $w$ instead may lead to $2w=b\pm(r+r')$. For example, in $C_{12}$ with generator $b$, take $r=b,r'=2b,w=2b$. Then $t=w$ already occurs in (5) and cannot be counted as a fifth zero.\qedm

\begin{lemma}
For rational interior points, $F_r(x)\sim F_{r'}(y)$ if and only if there is a unique $t\in\cN$ such that $(x,y)=(P_{r'}(t),P_r(t))$.
\end{lemma}
Put $U_r(x)=\tau_r f_+^*[x_+]$ and $\mathcal R(w)=b-\sigma w$, the latter used only as a permutation of geometric points. The zero divisor of the section $v(t)^{\mathsf T}F_r(x)v(t-\Rstar)$ is $U_r(x)+\mathcal R(U_r(x))$. Indeed, the grouping by ruling lines from Section 5 holds for geometric $t$. Both plane equations are base-point-free and differ locally only by units. The factors require $f_+(t-r)=x_+$ and $f_-(b-t-r)=x_-$, respectively; the second zero divisor follows from rationality and conjugation, with multiplicities preserved. The point sums of $v(t)$ and $v(t-\Rstar)$ are $b$ and $b+2\Rstar$, so the product sections are linearly independent. Equality of the zero divisors is thus equivalent to proportionality of the matrices.

More explicitly, the first zero divisor is given by $f_+(t-r)=x_+$. If $w$ is one of its points, $f_-(\sigma w-r)=x_+^q=x_-$, so $b-\sigma w$ belongs to the second zero divisor. Conjugation sends one double cover to the other, preserving the ramification index at each point. Here we use the Galois action on points and multiplicities, not an inseparable Frobenius pullback of sections.

Write $U=U_r(x)$ and $V=U_{r'}(y)$. Suppose $U+\mathcal R U=V+\mathcal R V$. The point sums of $U,V$ are $b+\Rstar+2r,b+\Rstar+2r'$, respectively, so they are different. If they were disjoint, then $U=\mathcal R V$, forcing $2r=-2r'$. Hence they have a common part consisting of one point $P_0$. Write $h'=r-r'$, $U=[P_0]+[w]$, and $V=[P_0]+[w-2h']$. After cancelling the common term and its $\mathcal R$ image, since $2h'\ne O$, the two remaining two-point multisets can match only by exchanging the entries. Thus $\mathcal R(w)=w-2h'$. It follows that $t=w-h'\in\cN$, giving the asserted reversed pairing and uniqueness. Conversely, substituting $w=t+h'$ and $P_0=b+\Rstar-t+r+r'$ gives equal zero divisors.\qedm

The last cancellation is worth making explicit, including multiplicities. Removing $[P_0]+[\mathcal R(P_0)]$ from the equal divisors leaves
\[
 [w]+[\mathcal R(w)]
 =[w-2h']+[\mathcal R(w-2h')].
\]
The point $w$ cannot equal $w-2h'$. Therefore the equality forces $\mathcal R(w)=w-2h'$, even if one of the original degree-two divisors has a repeated point. As $h'$ is rational on $X$, this equation gives $t+\sigma t=b$ for $t=w-h'$. In particular $\sigma^2 t=t$, so $t\in\Gamma$. The remaining point in $U$ determines $x_+=f_+(w-r)=f_+(t-r')$; the remaining point in $V$ determines $y_+=f_+(w-2h'-r')=f_+(t-r)$. Since the interior columns are rational points of the quadric, their second coordinates are the conjugates of these first coordinates. This recovers $x=P_{r'}(t)$ and $y=P_r(t)$, not the same-order pairing. The common point and the residual point determine $t$ uniquely; the reverse substitution gives the same two multisets. The reversal in this conclusion is essential to the next section.

\topic{Projection comparison in odd characteristic}{The discriminant gives the ordinary intersection count, and tangent planes correct the scalar exception}
There are two distinct steps here. First, the weight $q+1$ at each tangent-plane cell compensates for the excess of $q$ intersections when projective transformations coincide. This gives a symmetric weighted cross-product of incidence matrices. Second, that symmetry is used at precision $L^2$ to constrain the coordinates $d_a$ of solutions modulo $L$. The geometric counts are therefore converted into an algebraic statement about the logarithm table.

\begin{lemma}
If $2r'\ne\pm2r$, then $M_r^{\mathsf T}\mathcal W M_{r'}=M_{r'}^{\mathsf T}\mathcal W M_r$.
\end{lemma}
For interior columns $x,y$, put $F=F_r(x)$, $G'=F_{r'}(y)$, $B'=B_0(F,G')$, and define $\Delta=(B')^2-4\det F\det G'$. Write $\chi_2$ for the quadratic character of $k$, with $\chi_2(0)=0$. The ordinary intersections of the two graphs are the rational eigenlines of $F^{-1}G'$. 

For a direct calculation, put $A_0=F^{-1}G'$. Comparing the coefficient of $T$ in
\[
 \det(F+TG')=\det F\det(I_2+TA_0)
\]
gives $B'=\det F\operatorname{tr}(A_0)$, while $\det A_0=\det G'/\det F$. Hence $\operatorname{tr}(A_0)^2-4\det A_0=((B')^2-4\det F\det G')/(\det F)^2$. The denominator is a nonzero square, so it does not change the quadratic character.

The discriminant of its characteristic polynomial is $\Delta/(\det F)^2$, and the number of rational eigenlines is $1+\chi_2(\Delta)+q\ind{F\sim G'}$. By Lemma 5, the special cells shared by the two columns correspond exactly to proportionality of the matrices in the reversed order. Thus the weighted entry is
\[
 1+\chi_2(\Delta)+q\ind{F_r(x)\sim F_{r'}(y)}+q\ind{F_{r'}(x)\sim F_r(y)}. \tagg{6}
\]
This is symmetric by (4).

For a fixed pair of interior columns, there are four possible ordinary counts. A nonsquare discriminant gives no rational eigenline, a nonzero square discriminant gives two, and a zero discriminant gives one unless the matrix is scalar. A scalar acts trivially on the whole projective line and gives $\rho=q+1$ eigenlines, not one. Thus the last term of the unweighted count is exactly an excess of $q$. Under interchange of $r,r'$, the discriminant part is unchanged by (4), but the scalar condition may change. The special-cell term in (6) provides the scalar indicator for the reversed order with exactly the same coefficient $q$. It does not subtract existing incidences: it adds the missing counterpart. This is why the two scalar indicators together, but not either one alone, give a symmetric expression.

 The criterion $B'=0$ in \urlz{} fails here: for example, when $F=G'=I_2$, we have $B'=2$ and $q+1$ eigenlines, whereas for $F=I_2$, $G'=\operatorname{diag}(1,-1)$, we have $B'=0$ and two eigenlines.

If exactly one column is a boundary column, the other column is a graph and meets the specified row and column once each. Its pairing with the boundary column is $2/\rho$ for distinct hits and $2/\rho-1$ when they coincide, so (3) gives $2/\rho-\ind{B'=0}$. The equivalence between coincidence and $B'=0$ can be checked by putting the rank-one matrix into a form whose only nonzero entry is in the upper-left corner. If both columns are boundary columns, let $e_\pm$ indicate whether $v(t\pm r)=v(w\pm r')$. Their inner product is $2/\rho^2-(e_++e_-)/\rho+e_+e_-$. By (5) and $2(r\pm r')\ne O$, if both indicators were one, then $2t=b\pm2r$ or $2t=b\pm2r'$, contradicting $b\notin2T_1$. Hence $e_++e_-=\ind{B'=0}$. Boundary columns vanish on all special cells because neither divisor splits.\qedm

For the boundary calculation, one can verify the coefficients without any geometric intersection formula. With one boundary column, summing its two indicators against a graph gives $1+1$, since the graph meets every row and column once; their product contributes one only at the shared cell. After changing coordinates so that the rank-one matrix is $\operatorname{diag}(1,0)$, the shared cell is indexed by $D=E'=[0:1]$. For the other matrix $G'=(g_{ij})$, this cell belongs to its graph exactly when $g_{22}=0$, which is also the condition $B_0(F,G')=0$. With two boundary columns, denote the second pair of indicators by $\bar I,\bar J'$. Summing over the entire grid gives
\[
 \begin{aligned}
 \sum (I+J')(\bar I+\bar J')&=\rho(e_++e_-)+2,\\
 \sum (I+J')\bar I\bar J'&=e_++e_-,\\
 \sum IJ'(\bar I+\bar J')&=e_++e_-,\\
 \sum IJ'\bar I\bar J'&=e_+e_-.
 \end{aligned}
\]
Substitution in (3) yields the displayed inner product. These sums take place in the rational coefficient ring, or modulo $L^2$ where $\rho$ is a unit; they do not use field arithmetic in $k$.

\sub{Second-order precision and projection minors}
The residual of any lifted solution is divisible by $L$, so the product of two residuals vanishes modulo $L^2$. The vector $\Psi$ is chosen to be orthogonal to the matrix columns under the weighted pairing, while its self-pairing is $L$ times a unit modulo $L^2$. Subtracting the two residual pairings cancels the matrix terms and leaves the two-by-two minors of the projected coordinates, modulo $L$. Over the possibly composite modulus $L$, vanishing minors alone do not yet establish a free rank-one module; the unit-ideal argument in Section 9 is essential.

Put $u=s\bmod L$. In $\hR$ take $\hu=s-(s^d-1)/(ds^{d-1})$, so $\hu^d=1$. Write $z_*=\hu^2$. Since $s^d=(p^n)^{2j}$, the residue $(s^d-1)/L\equiv2jS_0\bmod L$ is a unit. As $q,q\pm1,2d,m$ are all units, $q-z_*=2q(s^d-1)/d$ is $L$ times a unit and $q-z_*^{-1}$ is a unit.

Here and below, a unit modulo $L^2$ is an element coprime to $L$. All prime factors of $L$ exceed $2q$, by the definition of $S_0$. In particular $q,q\pm1,2d,m$ and $2j$ are units, using the parameter bounds and $m\le q+4d$. Also $S_0$ is coprime to $L$. The binomial expansion
\[
 s^d=(1+S_0L)^{2j}\equiv1+2jS_0L\pmod{L^2}
\]
shows why $(s^d-1)/L$ is a unit modulo $L$. To understand the lift $\hu$, write $\delta=(s^d-1)/(ds^{d-1})$ in $\hR$. It is a multiple of $L$, so $\delta^2=0$ there. The expansion $(s-\delta)^d=s^d-ds^{d-1}\delta=1$ gives the desired lift. Similarly $z_*=s^2-2s\delta$, so $q-z_*$ is a multiple of $L$ with unit quotient modulo $L$. On the other hand $z_*\equiv q\pmod L$, and
\[
 q-z_*^{-1}\equiv q-q^{-1}=q^{-1}(q-1)(q+1)\pmod L
\]
is a unit. The same observations give the units $1-z_*^{\pm1},1-z_*^{\pm2}$ used below. Thus the two factors in (7) have deliberately different behavior: exactly one is divisible by $L$, with invertible quotient. This does not require $L$ to be prime.

 Define
\[
 \chi(t)=\hu^{-j_0(t)},\quad h_0(D)=\sum_{t\in\cN,\ v(t)=D}\chi(t),\quad
 \Psi(D,E')=\frac{h_0(D)+h_0(E')}{\mathcal W_{D,E'}}.
\]
Translation by $\Rstar$ preserves $\cN$ and multiplies $\chi$ by $z_*^{-1}$. Since $1-z_*^{\pm1},1-z_*^{\pm2}$ are units, $\sum_{\cN}\chi^i=0$ for $i=\pm1,\pm2$. The two conjugate terms are inverses, so $\sum h_0=0$ and $\sum h_0^2=m$, with only the two cross terms from each conjugate pair surviving in the sum of squares. The row and column sums of each interior column are one, and those of each boundary column are $1/\rho$. Thus $M_r^{\mathsf T}\mathcal W\Psi=0$. 

Indeed, translation by $\Rstar$ adds $2$ to $j_0(t)$, because $\sigma\Rstar=-\Rstar$. Reindexing the sums by this translation gives $(1-z_*^{-i})\sum_{t\in\cN}\chi(t)^i=0$, so invertibility forces each of these four sums to vanish. For a conjugate pair $t,\sigma t=b-t$, the indices $j_0$ are negatives of one another; hence $h_0(D)$ for this pair is $\chi(t)+\chi(t)^{-1}$. Squaring and summing over all nonsplit divisors gives $\sum_{t\in\cN}\chi(t)^2+2(m/2)=m$. Split divisors contribute zero. In the orthogonality computation, the numerator $h_0(D)+h_0(E')$ separates into a row function and a column function. Multiplication by $\mathcal W$ cancels the denominator defining $\Psi$. For an interior column its pairing with that numerator is just $\sum_D h_0(D)+\sum_{E'}h_0(E')=0$, since the graph meets each row and column once. A boundary column has constant row and column sums $1/\rho$, giving the same zero after multiplication by $1/\rho$.

The numerator for a special cell is $(1+z_*)\chi(t)+(1+z_*^{-1})\chi(t)^{-1}$. Consequently,
\[
 \begin{aligned}
 \Psi^{\mathsf T}\mathcal W\Psi&=2\rho m-\frac{2qm}{\rho}(2+z_*+z_*^{-1})\\
 &=\frac{2m}{\rho}(q-z_*)(q-z_*^{-1})\in L\hR^\times .
 \end{aligned}\tagg{7}
\]

\ld{The self-pairing, term by term} Here is the square-sum calculation behind (7). Put $H(D,E')=h_0(D)+h_0(E')$. Then $\Psi^{\mathsf T}\mathcal W\Psi=\sum H(D,E')^2/\mathcal W_{D,E'}$. With all weights equal to one, expanding the square gives
\[
 \begin{aligned}
 \sum_{D,E'}H(D,E')^2
 &=2\rho\sum_D h_0(D)^2+2\left(\sum_D h_0(D)\right)^2\\
 &=2\rho m.
 \end{aligned}
\]
At a special cell the reciprocal weight changes from $1$ to $1/\rho$, subtracting $q/\rho$ times the square of its numerator. The $m$ special cells are indexed once each by $t\in\cN$. Since $\chi(t-\Rstar)=z_*\chi(t)$, the numerator at the cell indexed by $t$ is the one displayed above. On squaring it, the terms containing $\chi(t)^2$ or $\chi(t)^{-2}$ sum to zero. The constant cross term sums to
\[
 2m(1+z_*)(1+z_*^{-1})=2m(2+z_*+z_*^{-1}).
\]
Subtracting $q/\rho$ times this expression gives the first line of (7). For its second line, expand $(q-z_*)(q-z_*^{-1})=q^2+1-q(z_*+z_*^{-1})$ and use $\rho=q+1$. The lift calculation above then proves the final membership in $L\hR^\times$. In particular this self-pairing is not zero modulo $L^2$ when $L>1$, even though it vanishes modulo $L$.

\begin{lemma}
Over $R$, consider the system $M_r p_b=d_{2r}\Psi$, with one common column $p_b$ and $d_a=d_{-a}$. For any two solutions, their projections satisfy $d_a d'_{a'}=d_{a'}d'_a\bmod L$.
\end{lemma}
Lift the two solutions arbitrarily to $\hR$. The weighted pairing of their residuals $M_rp_b-d_{2r}\Psi$ and $M_{r'}p'_b-d'_{2r'}\Psi$ is zero because both contain a factor $L$. Write $\langle f,g\rangle_{\mathcal W}=f^{\mathsf T}\mathcal W g$. On expansion the mixed terms vanish, giving
\[
 0=\langle M_rp_b,M_{r'}p'_b\rangle_{\mathcal W}
       +d_{2r}d'_{2r'}\langle\Psi,\Psi\rangle_{\mathcal W}\quad (\bmod L^2).
\]
Interchanging $r,r'$ and subtracting eliminates the matrix term by Lemma 6. Equation (7) forces $d_a d'_{a'}=d_{a'}d'_a\bmod L$. For $a'=\pm a$ this holds by definition.\qedm

The algebraic point of working modulo $L^2$ can be seen by writing $\langle\Psi,\Psi\rangle_{\mathcal W}=L\varepsilon$ with $\varepsilon$ a unit. The subtraction produces $L\varepsilon(d_a d'_{a'}-d_{a'}d'_a)=0$ modulo $L^2$. In integer representatives this means divisibility by $L^2$; cancelling one factor $L$ and then the unit $\varepsilon$ gives a zero minor modulo $L$. One must not divide by $L$ inside $\Z/L^2$ as if it were a unit. Nor does the conclusion assert that the lifted solutions satisfy the original equations modulo $L^2$; their residuals only need to be multiples of $L$. This is what makes the comparison possible without solving a stronger system.

\topic{Existence of the projection}{The genuine logarithms give a common projection solution}
The comparison in Section 7 restricts any solution but does not identify its mathematical content. We now exhibit a solution whose coordinates are related to genuine logarithms. Divisors record the zeros and poles of rational functions with their multiplicities; the weight functions translate these divisor relations into additive logarithm relations. The quotient construction transfers the identities to the common grid, where the circle identity supplies the matrix equations, including the boundary correction. This is an existence argument: the unknown logarithm homomorphism is never evaluated as part of constructing the system.

Fix a surjective group homomorphism $\Lambda:J^\times\to(R,+)$, from the multiplicative group of $J$ to the additive group of $R$. It vanishes on $k^\times$. The following weight functions are used only in the proof and are not evaluated when constructing the matrices.

\ld{Weight functions} For $U\in E(k_4)$, take $f_U\in k(E)^\times$ satisfying $\divi f_U=m(\sum_{i=0}^3[\pi^iU]-4[O])$. The rational degree-zero divisor in parentheses represents a class in $E(k)$, annihilated by $m$, so Riemann--Roch gives a function defined over $k$. Since $d>4$, its value at $P$ is defined and nonzero. Set
\[
 w^0(U)=\Lambda(f_U(P))/(4m),\qquad w_E(U)=w^0(U)+w^0(-Q)/(q-1).
\]

A useful way to interpret these weights is as an additive encoding of a rational function's divisor. Since $\Lambda$ is a homomorphism, multiplying nonzero function values adds their images in $R$. Moreover, $\Lambda$ kills $k^\times$ because $\gcd(q-1,L)=1$. Consequently the choice of a nonzero constant multiplying $f_U$ does not affect its weight. The evaluation point $P$ avoids the support of the divisor of $f_U$, because $P$ has degree $d>4$ and the support lies in $E(k_4)$. Thus the evaluations used to define the weights are legitimate.

Comparing the divisors of $\prod_U f_U^{\ord_U f}$ and $f^{4m}$, and comparing $f_U(\cdot+Q)$ with $f_{U-Q}/f_{-Q}$, we obtain from $\pi P=P+Q$ that
\[
 \begin{gathered}
 \sum_U(\ord_U f)w_E(U)=\Lambda(f(P)),\\
 w_E(\pi U)=w_E(U),\qquad w_E(U+Q)=q^{-1}w_E(U).
 \end{gathered}\tagg{8}
\]
The first identity applies to all nonzero $k$-rational functions whose divisors are supported on $E(k_4)$; the constant shift contributes zero. In particular, $w^0(U-Q)-w^0(-Q)=q w^0(U)$, which determines the sign of the constant shift.

\ld{From divisors to logarithms} For the first identity in (8), write $\divi f=\sum_U n_U[U]$. The coefficients satisfy $n_{\pi U}=n_U$ and $\sum_U n_U=0$. Hence
\[
 \begin{aligned}
 \divi\!\left(\prod_U f_U^{n_U}\right)
 &=m\sum_U n_U\left(\sum_{i=0}^3[\pi^iU]-4[O]\right)\\
 &=4m\sum_U n_U[U]=\divi(f^{4m}).
 \end{aligned}
\]
Functions on the complete curve with equal divisors differ by a nonzero constant; here it belongs to $k$. Evaluating at $P$, applying $\Lambda$ and dividing by the unit $4m$ therefore gives $\sum n_Uw^0(U)=\Lambda(f(P))$. The constant added to every weight disappears because the sum of the divisor coefficients is zero. Frobenius invariance follows directly from the equality of the divisors defining $f_U$ and $f_{\pi U}$.

For the translation rule, the divisor of $f_U(\cdot+Q)$ is $m(\sum_i[\pi^i U-Q]-4[-Q])$, the same as that of $f_{U-Q}/f_{-Q}$. The functions again differ only by a constant in $k^\times$. Now $f_U(P+Q)=f_U(\pi P)=f_U(P)^q$ because $f_U$ is defined over $k$. It follows that $w^0(U-Q)=q w^0(U)+w^0(-Q)$. Adding the constant $c=w^0(-Q)/(q-1)$ to both weight functions converts this affine relation into $w_E(U-Q)=q w_E(U)$: the required equality is exactly $(q-1)c=w^0(-Q)$. Replacing $U$ by $U+Q$ gives the translation rule in (8). The two different operations, Frobenius and translation, thus have simple but different effects on the weights.

Factor $\pi-1=\nu\varphi$. Then $\varphi\nu=\pi_1-1$, $\ker\nu=K$, and $\nu(V)=\iota(V)Q$ for $V\in G$. Put $w(U)=w_E(\nu U)$. It is invariant under $\pi_1$, and translation by $V\in G$ multiplies it by $q^{-\iota(V)}$. For $g_1\in k(E_1)^\times$ with divisor supported on $E_1(k_4)$,
\[
 \sum_U(\ord_U g_1)w(U)=\Lambda\left(\prod_{\nu Y_0=P}g_1(Y_0)\right). \tagg{9}
\]
Indeed, $\nu_*\divi g_1$ has degree zero and point sum zero. Choose a function over $k$ with this divisor and pull it back; the resulting function differs from $\prod_{V\in K}g_1(\cdot+V)$ only by a constant in $k^\times$. Apply (8). For every point of the fiber $\nu Y_0=P$, we have $\pi_1Y_0-Y_0=\varphi\nu Y_0=\varphi P=\Rstar$. Since the class of $\Rstar$ in $G/K$ has order $d$, we have $d\Rstar\in K$. Thus $\pi_1^d$ acts by translation by $d\Rstar$ and permutes the whole fiber. Each point has degree at least $d$, since its image under $\nu$ has degree $d$. Although the individual points need not be defined over $J$, all the values in the product are defined and nonzero (the divisor of $g_1$ is supported on $E_1(k_4)$ and $d>4$). The product is fixed by $\pi_1^d$, hence lies in $J^\times$ as required in (9).

For a more explicit view of (9), push the divisor $\sum_U n_U[U]$ of $g_1$ forward by $\nu$, obtaining $\sum_U n_U[\nu U]$ on $E$. The degree is zero and the point sum is zero, since $\nu$ is a homomorphism and the original divisor is principal. Let $f$ be a function over $k$ with this pushed-forward divisor. Its pullback has divisor equal to that of the product of all translates of $g_1$ by $K$: over each point $\nu U$, the preimages are exactly $U+K$, and $\nu$ is unramified. The product over the fiber above $P$ therefore equals $f(P)$ up to a constant in $k^\times$. Applying (8) to $f$ gives
\[
 \Lambda(f(P))=\sum_U n_U w_E(\nu U)=\sum_U n_U w(U).
\]
This proves the asserted relation between the divisor weights and the fiber product. The product, rather than a logarithm of a single value at an arbitrary lift of $P$, is necessary: individual points of the fiber need not belong to $J$. The Frobenius permutation of the fiber is what allows $\Lambda$ to be applied at all.

\ld{One common column} For $a\in T_1$, choose $U\in\Gamma$ such that $\pi_1U-U=a$. Set $d_a^*=u^{1+j_0(U)}w(U)$. Translation by $V\in G$ increases $j_0$ by $2\iota(V)$; since $u^2=q$ and $w(U+V)=q^{-\iota(V)}w(U)$, the definition is independent of the choice. Replacing $U$ by $\pi_1U$ gives $d^*_{-a}=d^*_a$. Put $\lambda_b=u^{1-\iota(c_b)}$ and $\theta(t)=\lambda_b w(t-\omega)=u^{-j_0(t)}d^*_{b-t-\sigma t}$. Take $p_b(x)=\lambda_b\sum_{F_b(U)=x}w(U)$, with the fibers counted with multiplicity; all their points are defined over $k_4$. Thus on the boundary $p_b(z_t)=(1+q^{-1})d^*_{b-2t}$, where the second preimage corresponds to $b+\Rstar-t$.

The definitions here are designed to remove the dependence on the choice of a lift. The equation $\pi_1 U-U=a$ has its solutions in a coset of $G$ in $\Gamma$. On changing a solution by $V\in G$, the factor $u^{1+j_0(U)}$ is multiplied by $u^{2\iota(V)}=q^{\iota(V)}$, exactly cancelling the change in $w(U)$. Also $\pi_1U$ has index $-a$ and the same $j_0$ and weight as $U$, which proves the sign symmetry. For $U=t-\omega$ we have
\[
 \pi_1 U-U=b-t-\sigma t,
 \qquad j_0(U)=j_0(t)-\iota(c_b).
\]
Substituting these in the definition of $d_a^*$ gives the stated expression for $\theta(t)$. Thus $\theta$ records a projected coordinate multiplied by a known factor depending on $t$.

The boundary formula follows from the two-point fibers of $F_b$. For $t\in T_1$ the two corresponding points in the translated coordinates are $t$ and $b+\Rstar-t$. Since $j_0(t)=0$, the first contributes $\theta(t)=d^*_{b-2t}$. The other is obtained from the rational point $b-t$ by translating by $\Rstar$, so its weight is $q^{-1}\theta(b-t)=q^{-1}d^*_{2t-b}=q^{-1}d^*_{b-2t}$. Adding gives the factor $1+q^{-1}$. The common column $p_b$ is indexed by $x$ alone, not by $r$; all parameters must use this same column in Lemma 7.

\ld{Circle identity} A $k$-rational plane for the twisted rational structure of Section 5 has a Hermitian bilinear representation $B_H$ over $k_2$. Its equation and its conjugate transpose span the same line. If $B_H+B_H^*=0$, multiply by a nonzero trace-zero scalar; otherwise take the sum. Substituting $(X,X^q)$ on the affine chart gives
\[
 A X^{q+1}+B X+B^q X^q+C,\qquad A,C\in k,\quad B\in k_2.
\]
The homogeneous degree is $\rho=q+1$. For $A\ne0$, completing the square in the norm reduces the equation to $\operatorname{N}_{k_2/k}(X+B^q/A)=\lambda$ for some $\lambda\in k$. For $\lambda\ne0$ there are $q+1$ distinct roots in $k_2$, and for $\lambda=0$ there is one root of multiplicity $q+1$. For $A=0$ and $B\ne0$, the trace equation gives $q$ distinct affine roots in $k_2$, together with one simple root at infinity. If $A=B=0$, the sole root is infinity with multiplicity $q+1$. Thus all roots lie in $\PP^1(k_2)$, the parameter set $\cP$; they need not lie in $\PP^1(k)$. For example, $X^{q+1}-1$ has only the two roots $\pm1$ in $k$ but $q+1$ roots in $k_2$. The single-root cases correspond exactly to rank-one Hermitian matrices, hence to tangent planes of $\cQ$. Let $n_x$ denote the root multiplicities.

In (9), compare $B_H(F_b,F_b^q)$ and $B_H(F_b,F_b(\cdot+\Rstar))$, first multiplying each by its coefficient conjugate so that it is defined over $k$. Since $F_b$ is defined over $k$, $F_b(Y_0)^q=F_b(Y_0+\Rstar)$, and the two expressions and their conjugates take equal values on the fiber. Both expressions are nonzero: the former has four distinct powers after substitution, while the latter comes from a nonzero plane section of the quartic curve. Before multiplication by the conjugates, the zero section divisors are $\sum_x n_x F_b^*[x]$ and $\tau_{-\omega}C_r$, respectively; the poles to be subtracted are $\rho Z_\infty$ and $Z_\infty+\tau_{-\Rstar}Z_\infty$, where $Z_\infty=F_b^*[\infty]$. The two pole weights agree, conjugation preserves the weights, and division by two gives $\sum_x n_xp_b(x)=\sum_{t\in C_r}\theta(t)$.

To unpack this equality, regard the bilinear plane equation as a section of bidegree $(1,1)$ in the two projective coordinates. Pulling it back along $(F_b,F_b^q)$ gives a section of degree $\rho$ in $F_b$; its divisor of zeros is the sum of the fibers over its roots with their multiplicities $n_x$. When passing to the affine rational function, we subtract $\rho Z_\infty$. This includes any cancellation at infinity: the homogeneous zero divisor counts a root there when the affine polynomial has smaller degree. Pulling back instead along $(F_b,F_b(\cdot+\Rstar))$ gives the plane section $C_r$ translated by $-\omega$, and the subtracted divisor is $Z_\infty+\tau_{-\Rstar}Z_\infty$.

If $w(Z)$ denotes the sum of the weights of a divisor with multiplicity, then $w(\tau_{-\Rstar}Z_\infty)=q w(Z_\infty)$ by the translation rule for $w$. The two subtracted weights therefore agree, since $1+q=\rho$. The product with the coefficient-conjugate function doubles each weight sum, because $w$ is invariant under Frobenius. Equality of the values on the fiber above $P$, followed by (9), gives equality of the original weight sums after dividing by the unit $2$. Multiplying by $\lambda_b$ then converts the first weight sum into $\sum_x n_xp_b(x)$ and the second into $\sum_{t\in C_r}\theta(t)$. This explains why the root counts of a plane equation produce the particular common column introduced above, with no logarithms evaluated by the algorithm.

 Divide by $\rho$ for tangent planes. More explicitly, a boundary point on a nontangent plane is counted once, and each occurrence on the right contributes $q p_b(z_t)/\rho$. The coefficient on the left becomes $I+J'-IJ'-(I+J')q/\rho$. For $t\in\cN$, we have $b-(t-r)-\sigma(t-r)=2r$ and $j_0(t-r)=j_0(t)$; use $-2r$ for the other half. Hence $M_rp_b=d^*_{2r}\Psi$.\qedm

\ld{From the circle identity to the matrix row} The two types of contributions to this last equation can be separated explicitly. For a nontangent cell, all $n_x$ at roots are one. A rational curve point $t$ lies in the first part of $C_r$ if and only if $D=v(t+r)$, and in the second if and only if $E'=v(t-r)$. With the indicators $I,J'$ of (3), the point occurs with multiplicity $I+J'$ in $C_r$, but its column occurs on the left of the circle identity just once if either indicator is one. Its left coefficient before moving terms is therefore $I+J'-IJ'$. By the boundary formula,
\[
 \theta(t)=\frac{q}{q+1}p_b(z_t)=\frac{q}{\rho}p_b(z_t)
 \qquad(t\in T_1).
\]
Moving the rational contributions on the right to the left changes the coefficient to
\[
 I+J'-IJ'-\frac q\rho(I+J')
 =\frac{I+J'}\rho-IJ',
\]
exactly (3). In particular, when both translated divisors contain $t$, it is counted twice on the right but once on the left; that explains the negative correction at their common cell.

A nonsplit divisor $D=v(t)$, $t\in\cN$, contributes instead
\[
 \theta(t-r)+\theta(\sigma t-r)
 =d^*_{2r}\big(u^{-j_0(t)}+u^{-j_0(\sigma t)}\big)
 =d^*_{2r}h_0(D)\pmod L.
\]
Here $b-t-\sigma t=0$, and $r$ is rational on the twist. The second divisor contributes $d^*_{-2r}h_0(E')=d^*_{2r}h_0(E')$. A split divisor has no such contribution. Thus the interior incidence terms and the corrected boundary coefficients have precisely $d^*_{2r}(h_0(D)+h_0(E'))$ as their right-hand side for a nontangent cell. For a tangent cell there is only one rational point of the quadric in the plane, with multiplicity $\rho$, and no rational point in $C_r$. Its two nonsplit divisors contribute the same expression on the right; dividing by $\rho$ gives the ordinary unit entry at the tangent point and the right-hand side divided by $\rho$. Combining the cases amounts exactly to dividing the numerator by $\mathcal W_{D,E'}$, as in the definition of $\Psi$. In this way the weight used earlier to establish symmetry is also the normalization required by the true logarithmic equations.

\topic{Assembly and complexity}{Obtaining a common scale from the projection and solving the input instance}
The last step makes the existence result computationally useful. The generating ratios from Lemma 2 imply that the genuine projection has coordinates generating the unit ideal. Together with Lemma 7, this makes the projected module free of rank one. A generator may differ from the genuine vector by an unknown unit $\kappa$, but the same scale applies to both input elements $g,h$, so the discrete logarithm congruence is unchanged. The remaining work is deterministic modular elimination, the two-pass decoder, and recombination with the directly handled small-prime components. The proof also accounts for the bit costs of building the auxiliary fields and curves, rather than treating them as given.

\ld{Recovering ratio logarithms} For $U_0\in T$, choose $U$ such that $\nu U=U_0$. Since $\pi_1U-U=\varphi U_0$, we have $U\in\Gamma$, and since $U+\pi_1 U\in K$, we have $j_0(U)=0$. Thus $d^*_{\varphi U_0}=u w_E(U_0)$. For $z=x(U_0)\in S$, the points $U_0$ and $-U_0$ are conjugate. Applying (8) to $(x-z)/(x-z_0)$ gives
\[
 2u^{-1}(d^*_{\varphi U_z}-d^*_{\varphi U_{z_0}})
    =\Lambda\left(\frac{\alpha-z}{\alpha-z_0}\right),\qquad x(U_z)=z. \tagg{10}
\]

To obtain (10) directly from (8), note that $U_z$ and $-U_z$ are distinct for the retained abscissas: a rational $2$-torsion preimage would map to $O$ and has already been excluded. The rational function $(x-z)/(x-z_0)$ therefore has divisor $[U_z]+[-U_z]-[U_{z_0}]-[-U_{z_0}]$, including the trivial case $z=z_0$. Its value at $P$ is the displayed ratio. Frobenius invariance identifies the two weights over each abscissa, and the equality $w_E(U_z)=u^{-1}d^*_{\varphi U_z}$ gives the factor $2u^{-1}$ in (10). Thus only differences of the projected weights are needed, not their absolute values.

Lemma 2 and the surjectivity of $\Lambda$ imply that the coordinates of the projection $d^*|_{\mathcal A}$ generate the unit ideal. If $\sum c_a d_a^*=1$, Lemma 7 gives $d'=(\sum c_a d'_a)d^*$ for every projection $d'$. Hence the projection is precisely a free rank-one module, though the kernel of the full system may be larger.

\ld{Why vanishing minors imply a free rank-one module here} The generating property of the sample ratios is used in a different way from exponent decoding. A surjective group homomorphism maps a set of multiplicative generators to additive generators of $R$. Each such image in (10) is a linear combination of entries of $d^*$, so their ideal contains $1$. For any projection $d'$, the minor equation can be written $d_a^*d'_b=d_b^*d'_a$. Multiply by $c_a$ and sum over $a$ to obtain $d'_b=(\sum_a c_a d'_a)d_b^*$. Conversely all multiples of $d^*$ are projections because the system is linear. The map $R\to R^{\mathcal A}$ taking $v$ to $vd^*$ is injective by $\sum c_a d_a^*=1$. This proves freeness, not only a constraint on minors. Over a composite modulus there need not be an individual unit entry: for example, $(2,3)$ over $\Z/6$ generates the unit ideal through its coordinates but neither entry is a unit. This is why the algorithm below extracts a generator componentwise instead of just selecting a coordinate and inverting it.

\ld{Unfactored modulus} Start with the identity matrix $B$, maintaining its image as the kernel of the rows already processed. For a new row $w$, first compute $wB$ modulo $L$. Reduce it to $(r_0,0,\ldots,0)$ by successive two-column B\'ezout operations, pairing the first entry with each remaining entry. For integer representatives $a,b$ of the two entries, put $r_1=\gcd(a,b)$ and choose $c,e$ with $ca+eb=r_1$. If $r_1=0$, skip the pair; otherwise right-multiply the two columns by
\[
 \begin{pmatrix} c&-b/r_1\\ e&a/r_1\end{pmatrix}.
\]
This matrix has determinant one and sends $(a,b)$ to $(r_1,0)$. Apply each operation both to the row and to the corresponding columns of $B$, using the old pair of columns simultaneously for the two new columns; reduce the results modulo $L$. If $U$ is the product of these operations, then $wBU=(r_0,0,\ldots,0)$ modulo $L$. Finally scale the first column by $L/\gcd(r_0,L)$, giving $BU\operatorname{diag}(L/\gcd(r_0,L),1,\ldots,1)$ with image exactly the new kernel. The projected columns generate the desired module. Set the remaining modulus $m_0=L$. Scan all coordinates $b'$ of all columns, putting $m_1=\gcd(m_0,(b')^{\lceil\log_2 L\rceil})$. This retains the full powers in $m_0$ of the prime factors dividing $b'$. Thus $\gcd(m_1,m_0/m_1)=1$. The current column is a generator modulo $m_0/m_1$ if this modulus is greater than one. Save that component, omitting modulus one, set $m_0=m_1$, and continue. Because all entries together generate the unit ideal, the remaining modulus eventually equals one. Combining by the Chinese remainder theorem gives the projection $\widetilde d=\kappa d^*$, with $\kappa\in R^\times$. Substitute it on the left of (10) to obtain the table $b_z$.

The kernel update and the subsequent scan solve different problems. In the update, after reducing the new row to $r_0$ times the first coordinate, a coefficient vector lies in its kernel precisely when its first entry is a multiple of $L/\gcd(r_0,L)$. Scaling that column imposes this condition, and no other condition. Hence the image invariant holds even when $B$ is not invertible. In the scan, each projected column has the form $v d^*$. If one coordinate of it is a unit modulo a divisor $m_0/m_1$, then $v$ is a unit there as well. The current column therefore generates the projection over this component. The power $\lceil\log_2 L\rceil$ in the gcd test ensures that a prime dividing the scanned coordinate occurs to at least its full exponent in $m_0$, so each separated modulus is coprime to the remaining one. This separates components without learning their prime factors. If a prime still divided the final remaining modulus, every scanned coordinate would be divisible by that prime, contrary to the unit-ideal property of the generating columns. Thus CRT combines genuine generators on coprime components to a genuine generator modulo $L$. The resulting scale $\kappa$ is a unit, but the algorithm does not need to compute it or identify $d^*$.

\ld{Solving the input} If $L=1$, skip the logarithm-table construction and the entire $L$ component below, assigning it period one and no congruence. For $L>1$, introduce a generator $\gamma$ of $F^\times$ for the analysis only, and take $\Lambda=\log_\gamma\circ\operatorname{N}_{J/F}\bmod L$. This is a surjective group homomorphism as required in Section 8. For $w=g,h$, put $y_w=[\kappa\log_\gamma w]_L$. The directly computable samples satisfy
\[
 w^{S_0 b_z}=\left(\frac{\alpha-z}{\alpha-z_0}\right)^{(N/L)y_w}.
\]

\ld{Why the scaled table suffices} This is the step that converts the scaled table into actual input information. To verify the identity, set $r_z=(\alpha-z)/(\alpha-z_0)$, and for the analysis write
\[
 \ell_w=\log_\gamma w\pmod M,\qquad
 \ell_z=\log_\gamma\operatorname N_{J/F}(r_z)\pmod M.
\]
Since $\widetilde d=\kappa d^*$, equation (10) gives $b_z\equiv\kappa\ell_z\pmod L$. The norm is the power $r_z^{N/M}$, as the multiplicative groups have orders $N$ and $M$. Therefore, using $M=S_0 L$,
\[
 \begin{aligned}
 w^{S_0b_z}&=\gamma^{S_0\ell_w b_z},\\
 r_z^{(N/L)y_w}&=(r_z^{N/M})^{S_0y_w}
 =\gamma^{S_0\ell_z y_w}.
 \end{aligned}
\]
The two exponents agree modulo $M$: their difference is divisible by $S_0L$ because $\ell_w b_z\equiv\ell_z y_w\pmod L$. This proves the sample identity without assuming that $\gamma$, $\ell_w$, $\ell_z$, or $\kappa$ is known.

To see the input to Lemma 2 literally, put $X_w=(N/L)y_w$. Then $0\le X_w<N$ and with $\beta=-1/\alpha$ the known sample at $z$ is
\[
 w^{S_0b_z}=(1+\beta z_0)^{-X_w}(1+\beta z)^{X_w}.
\]
The first factor is an unknown common multiplier independent of $z$, just as allowed in Lemma 2. The decoder recovers $X_w$ and hence $y_w$ exactly. In particular it returns scaled logarithms, not merely membership information. Since $\kappa$ is a unit modulo $L$, multiplying the congruence $\ell_g x\equiv\ell_h\pmod L$ by $\kappa$ leaves its solution set unchanged. The same reasoning applies even when $\ell_g$ is not a unit; this is why the final step solves a general congruence rather than dividing by $y_g$ without checking it.

Use Lemma 2 with $\beta=-1/\alpha$ to recover the exponent in $[0,N)$ and divide by $N/L$ to obtain $y_w$. The congruence $y_g x\equiv y_h\bmod L$ has period $L/\gcd(y_g,L)$ and is solvable precisely when $\gcd(y_g,L)\mid y_h$. Solve it by extended gcd if solvable; if $y_g=0$, the period is one and it is solvable exactly when $y_h=0$.

For each $\ell^v\parallel S_0$, raise $g,h$ to the power $M/\ell^v$. Repeatedly raise to the power $\ell$ to determine the order $\ell^b$ of the base and check whether the target is annihilated by that order. Denote the projected base and target by $G_\ell,H_\ell$. If the check succeeds, the target belongs to the cyclic subgroup generated by the base. Having obtained the first $i<b$ digits represented by $v_i$, compare $(H_\ell G_\ell^{-v_i})^{\ell^{b-1-i}}$ with $(G_\ell^{\ell^{b-1}})^j$. The unique match $0\le j<\ell$ is the next digit. If a component is unsolvable, record failure and omit its digit or congruence solving, but continue computing the base orders in all components. The exact order of $g$ is the product of the coprime periods, regardless of solvability. If all components are solvable, combine their congruences by the Chinese remainder theorem, omitting every period-one component, and return the least nonnegative representative (zero if all periods are one). Otherwise $h$ raised to the computed exact order is not one, certifying that no solution exists.

\ld{Effectivity} Construct $k,k_2$ by enumeration, and enumerate nonsingular equations $y^2=f_3(x)$, allowing an $x^2$ term. The quotient curve can be given coordinates $\sum_{h\in H}x(U+h)$ and $\sum_{h\in H}y(U+h)$. To compute the first coordinate explicitly as a rational function of $x=x(U)$, write $f_3(x)=x^3+a_2x^2+a_4x+a_6$. Pair the nonzero kernel points $h$ and $-h$ when $h\ne-h$. With $a=x(h)$, their combined contribution, by the addition law, is
\[
 \frac{2(f_3(x)+f_3(a))}{(x-a)^2}-2(x+a+a_2).
\]
For a nonzero $2$-torsion point $h$ (so $f_3(a)=0$), the single contribution is $f_3(x)/(x-a)^2-(x+a+a_2)$. The term for $h=O$ is $x$. These expressions can be assembled by rational-function arithmetic over $k$. For each of the two coordinate sums, at a kernel point only the summand translated from the pole at $O$ has a pole there. Thus the leading poles cannot cancel: they have orders two and three, respectively, at every kernel point. The quotient is unramified, so the two descended coordinates have their unique poles at the quotient origin, of orders two and three. Riemann--Roch gives a Weierstrass equation; interpolation at $6d+1$ distinct nonkernel rational points suffices. The first coordinate is a rational function of $x$ of degree $d$ (it is invariant under negation and has degree $2d$ on the original curve). Equate it to $x_1(\Rstar)$ and clear the denominator in reduced form to obtain the irreducible polynomial of degree $d$ for $\alpha$.

After constructing $J$, solve the $\F_p$-linear equation $v^p=v$ in $J[X]/(f)$ and recursively split using $\gcd(v-c,f)$ for $c\in\F_p$, to obtain the embedding. Here take a nonconstant Frobenius-fixed vector: the quotient algebra is a product of fields, with fixed space $\F_p$ in each component. All matrices can be generated by enumerating points over $k_2$ and determining planes from three distinct points. There are $O(q^3)$ rows and $O(q^2)$ columns. The integers $M,L,L^2$ have bit length $O(n\log p)$, whereas $N=q^d-1$ and the associated exponents have bit length $O(n\log(pn))$, since $s<32pd$. Writing $C_0=O(q^2)$ for the number of columns, computing $wB$ costs $O(C_0^2)$ ring operations. At most $C_0-1$ two-column B\'ezout updates each cost $O(C_0)$ ring operations and one extended gcd; the final column scaling costs $O(C_0)$. Thus modular elimination uses $O(q^4)$ modular-ring and extended-gcd operations per row, or $O(q^7)$ operations for elimination alone. Intermediate modular elements can always be reduced. The prime-field dimension of $J$ is $2jd$. All steps, including preprocessing, therefore take deterministic $(pn)^{O(1)}$ bit time.\qedm

\topic{An independent branch}{A purely algebraic vanishing-order bound for ternary trace samples}
This result can be read separately from the main algorithm. It gives another way to obtain a bound of the type used by the two-pass interpolation argument, but for a different sample condition. It does not replace the elliptic-curve construction used in Sections 4--9.

This section concerns only the trace technique of Section 2 of \urlz{}. For an ordinary elliptic curve $y^2=f_3(x)$ in odd characteristic, the points are selected by whether $f_3$ is a square. Directly replacing the equation by $y^3-y=T+c/T$, for $c\ne0$, gives a degree-three Artin--Schreier cover with two simple poles. Each different exponent is $2(3-1)=4$, so Riemann--Hurwitz gives genus two. There is no automatic equivalence between this trace condition and the twist samples of Section 4.

\begin{lemma}
Let $s=3^h\ge64d$, $d\ge2$, $q=s^2$, $c\in k^\times$, and $\eta\in\F_3$. Let $S$ be the set of solutions of $\tr_{k/\F_3}(t+c/t)=\eta$ in $k^\times$, or its complement in $k^\times$. Suppose $W(t)=G(t^s)$ holds on $S$, $\deg W,\deg G\le 2ds$, and $W\ne0$. Then $[\ord_\xi W]_s\le6d+7$ for every $\xi\ne0$.
\end{lemma}
Put $f=T+c/T$, $U=-\eta+\sum_{i<h}f^{3^i}$, and $V=\sum_{i<h}(T+c^s/T)^{3^i}$. Take $I=1-(U+V(T^s))^2$ or $(U+V(T^s))^2$, which is the indicator of $S$ on $k^\times$. Modulo $T^{q-1}-1$,
\[
 T I W\equiv T I G(T^s)\equiv Z=U^2A_2+UA_1+A_0.
\]
Here the $A_i$ contain only terms whose exponents modulo $s$ lie in $[0,l)$, where $l=2d+2$. Specifically, expand the right-hand side in powers of $U$, and in each coefficient replace $T^{js+1}$ by $T^{is+a+1}$, writing $j=as+i$, $0\le i<s$. Since $-2s/3\le j\le 2ds+2s/3$, we have $-1\le a\le2d$, so the exponents of $Z$ lie between $-2s/3$ and $q-s+2d+1+2s/3$.

\ld{Isolating one translate} For $m=s$ or $q$, consider zero, the signed powers $1,3,\ldots,m/3$, and signed sums of two such powers. Write $a_m=4m/9$ and use circular distance modulo $m$. If the largest power is absent, the absolute value is at most $2m/9$, so the distance from $a_m$ is at least $2m/9$. If it occurs twice, the possible positions $0,\pm2m/3$ have distances $4m/9,2m/9,m/9$, respectively (in the order $0,+2m/3,-2m/3$). If it occurs once together with $\pm m/9$, the four positions are
\[
 4m/9,\quad 2m/9,\quad -2m/9,\quad -4m/9,
\]
whose distances from $a_m$ modulo $m$ are $0,2m/9,3m/9,m/9$, respectively. In the remaining case the position is $m/3+u$ or $-m/3+u$, with $|u|\le m/27$ (including $u=0$ for a single power). The first has distance at least $2m/27$. The second reduces into $[17m/27,19m/27]$ and has distance at least $5m/27$. These cases exhaust the positions. Hence the distance from $a_m$ to every other position is at least $2m/27$, and the only ordered pairs producing the residue $a_m$ are the two orders of the positive powers $m/3,m/9$.

Consequently the coefficient of $I$ at $4q/9$ is $\epsilon=\pm2$. Every other exponent $v$ of $I$ is in $[-2q/3,2q/3]$ and has distance at least $2q/27$ from $4q/9$ modulo $q$. For the distance modulo $q-1$, it suffices to compare shifts by $0,\pm(q-1)$: larger multiples are farther away in this range. Replacing the shifts by $0,\pm q$ changes each distance by at most one. Thus the circular distance between the translate $Z_0=\epsilon T^{4q/9+1}W$ and all other translates in $TIW$ modulo $q-1$ is at least $2q/27-2ds-1>2s$, using $s\ge64d$ and $d\ge2$. By $s\ge64d$ and $d\ge2$, the interval $[4q/9+1,4q/9+1+2ds]$, enlarged by $2s$ at each end, lies inside $(q/3,2q/3)$. Shifting this middle interval by $-(q-1)$ puts it below $-2s/3$, and shifting by $q-1$ puts it above $q-s/3+2d+1$. Thus its exponents have unique representatives modulo $q-1$ in the allowed exponent range of $Z$. The congruence therefore identifies $Z_0$ as a summand of $Z$, whose support has distance greater than $2s$ from that of $Z-Z_0$.

\ld{Two projections} Let $P_j$ retain terms whose exponents modulo $s$ lie in $[j,j+l)$. Set $Q_2=2^{-1}T^{-4s/9}P_{4s/9}$ and $Q_1=T^{-s/3}P_{s/3}$. Since $l<2s/27$, the preceding distance bound for $m=s$ isolates the term of $U^2$ at $4s/9$ (coefficient $2$) from all other terms of $U^2,U,1$, giving $Q_2 Z=A_2$. After subtracting $U^2A_2$, the exponent $s/3$ of $U$ (coefficient $1$) has distance at least $2s/9$ modulo $s$ from zero and all its other signed powers. Thus applying $Q_1$ to the remainder gives $A_1$. Thus $\mathcal D_0=(1-P_0)(1-UQ_1)(1-U^2Q_2)$ annihilates $Z$. Its exponent displacements lie in $[-16s/9,2s/9]$, a range of width $2s$, so it also annihilates $Z_0$. It commutes with multiplication by $T^{4q/9}$. Reversing the two projections shows that $TW$ also has the above three-term form.

\ld{Local norm} Write the three coefficients as $\sum_{i<l}T^i A_{ji}(T^s)$, and divide by $(T-\xi)^{s m_0}$, where $m_0$ is the minimum order at $\xi^s$ of a nonzero $A_{ji}$. Modulo $(T-\xi)^s$ we obtain $\sum_{j=0}^2P_j^*(T)U^j$, where $\deg P_j^*<l$ and they are not all zero. Since $U^3-U=f^s-f$, locally we can use $Y^3-Y=f(\xi)^s-f$. This cubic is irreducible because its simple poles preclude any rational-function root. Multiplying the expression of degree at most two in $Y$ over $Y,Y\pm1$ gives a nonzero norm, of degree at most two in the right-hand side (the total degree in $Y$ is at most six, and the translation-invariant ring is generated by $Y^3-Y$). Multiplying by $T^2$ yields a nonzero polynomial of degree at most $3(l-1)+4=6d+7<s$. The other factors in the product are regular, giving the desired bound on the order modulo $s$.\qedm

If $|S|\le ds$, choose $\xi\notin k$ and set $W=(T-\xi)^{s-1}\prod_{t\in S}(T-t)$ and $G=0$, a contradiction. For the reverse matching, replace $c$ by $c^s$. Thus Section 3 applies with $e=6d+7$.

\topic{Research record}{Evidence, comparison, and further review}
\ld{Proof scope} Sections 2--9 establish the main theorem. Lemmas 1 and 4--7 contain the principal geometric and comparison arguments. The complexity conclusion asserts only the existence of a constant exponent. The literature search did not find a public manuscript with the same extension, but we make no claim of priority.

\sub{Use of AI}
The research derivations and the main manuscript were generated primarily by GPT-6.3 Astra. No Anthropic products were used. The main proof has undergone two independent paper-based mathematical reviews by Codex. In addition, Codex used Lean 4/Mathlib to check selected algebraic lemmas, including square-zero lifting modulo the square of a composite modulus, residual cancellation, and rank-one projection. The second-round report records a successful Lean run covering 60 general theorems and three finite instances. No comprehensive line-by-line formalization of the manuscript or comprehensive human review is claimed. The Lean proof of \urlz{} has not been replayed here.

\sub{Formal verification}
\label{sec:formal-verification}
The end-to-end Lean verification of the paper's main theorem is exposed as \href{https://github.com/Mehrak25519/odd-dlog-lean/blob/v1.0.0/src/EndToEnd/Public.lean}{\textcolor{verificationblue}{\texttt{EndToEnd.verified}}} in the fixed \href{https://github.com/Mehrak25519/odd-dlog-lean/tree/v1.0.0}{\textcolor{verificationblue}{\texttt{v1.0.0} release}}. The verified statement covers the exact order of the base, the least nonnegative discrete logarithm or a no-solution result, and a deterministic step bound including preprocessing. The release \href{https://github.com/Mehrak25519/odd-dlog-lean/blob/v1.0.0/README.md}{\textcolor{verificationblue}{README}} gives the pinned Lean 4.19.0/Mathlib environment and the clean replay command. This is an end-to-end verification of the stated main theorem, not a claim that every line of the manuscript is separately formalized; later research is outside the release's scope.

\sub{Exact checks under three sets of parameters}
Run \texttt{python check\_odd.py} with Python 3.10 or later and NumPy, keeping assertions enabled. Modular arithmetic uses integers, and the underlying finite fields use a ternary polynomial basis. The script enumerates the complete nonzero multiplicative orbit according to the specified primitive polynomial for the finite checks. This enumeration is not part of the candidate algorithm.

\ld{Table construction} Take $q=9,d=8,L=41$, and encode $\F_{81}=\F_3[w]/(w^4+w+2)$ in base three with the low-order digits first. Enumeration gives $y^2=x^3+43x^2+2$ (the numbers are field-element encodings), $Q=(0,42)$, $b=(42,15)$, and $Z=(44,0)$. Here $H=E(k)$, so $\varphi=\pi-1$, $\nu=1$, $T_1=C_{12}$, and $Z$ lies in the image of doubling. Each plane is independently determined by three distinct points. The eight admissible $r$ give sixteen comparable pairs. The unweighted matrices have 256 asymmetric entries, with 128 projective-transformation coincidences paired with reversed tangencies; after weighting, there are no asymmetric entries. Equation (7) is $1476\bmod1681$. The $800\times84$ system modulo $41$ has a one-dimensional kernel, with projection the line spanned by $(25,1)$. A degree-eight field is independently constructed from the abscissas in the fiber $\pi P-P=Q$. For $z=(42,76,1,43)$, the true projected ratio logarithms are $(0,2,2,0)$, while the table gives $(0,25,25,0)$, with scale $33$. This example tests only the geometry and projection; it does not meet the asymptotic interpolation parameters.

\ld{Nontrivial quotient map} Take $q=27$, $m=36$, $d=12$, and $L=757$ to test the case $p\mid d$ and $|K|=3$. Constructing the quotient curve with coordinate sums gives $T_1=C_{20}$. Four grids and six parameter pairs yield 216 coincidences and 216 reversed tangency corrections. The $3136\times734$ system has a one-dimensional kernel, and the projection is spanned by $(419,76,513,1)$. The scale relating eight independently computed ratio logarithms to the table is $355$. Here $q$ is not a square. For table construction it suffices to take $u=27^2\bmod757$, satisfying $u^2=q$ and $u^{12}=1$; (7) was directly checked to be $757$ times a unit. The two-graph interpolation is not invoked in this field.

\ld{Interpolation} Take $s=27,d=2,B=6$, with $Y:y^2=x^3+x^2+1$ and $|Y(\F_{729})|=684$. After removing the abscissas $0,1$, there are 341 left, and $\M^2/2=156$. Although this is below the simplified sufficient threshold, all inequalities and unramifiedness conditions actually used were checked directly. All ten given exponents are recovered, including zero, $N-1$, and three cyclic carries. The three checks were not combined into an end-to-end run at large parameters.

\clearpage
\sub{Original literature and formalization boundaries}
\href{https://arxiv.org/pdf/1906.10668}{Kleinjung--Wesolowski, Theorem 1.1} gives expected time $(pn)^{2\log_2 n+O(1)}$.\par
\href{https://arxiv.org/pdf/2206.10327}{Lido v2, Theorem 1.1} gives expected time $(\log|F|)^{O(\log\log |F|)}$ for $n>p$.\par
\href{https://github.com/google-research/google-research/blob/4a7bc8a/cogentic_research_papers/discrete_logarithm/paper.pdf}{Cogentic, 4a7bc8a, Theorem 1.2} reports Las Vegas expected time
\[\exp((2+o(1))(\ln n)^2/\ln\ln\ln n)\]
for fixed $p$.\par
See also the deterministic preprints for arbitrary characteristic by \href{https://hexagonmath.org/pdf/2612.00587v1}{Sulmone} and \href{https://hexagonmath.org/pdf/2612.01628v1}{Zhang's lattice Gauss sum algorithm}. For curve existence, see \href{https://www.numdam.org/item/10.24033/bsmf.2107.pdf}{Voloch (1988), pp. 455--456 and Lemma 1}.

\urlz{} Kaiyi Zhang, \textit{A deterministic polynomial-time algorithm for discrete logarithms in binary fields}, manuscript v1.2, 2026-12-14. This work follows Sections 2--7 and 24, rewriting the odd-characteristic steps. The \href{https://github.com/kzoacn/math/blob/binary-dlog-v1.2/lean/binary-dlog/formal/BinaryCM/Main.lean}{input--output theorem}, \href{https://github.com/kzoacn/math/blob/binary-dlog-v1.2/lean/binary-dlog/formal/BinaryPT/PublicStatement.lean}{public statement}, \href{https://github.com/kzoacn/math/blob/binary-dlog-v1.2/lean/binary-dlog/formal/BinaryPT/Solve.lean}{theorem entry point}, and \href{https://github.com/kzoacn/math/blob/binary-dlog-v1.2/lean/binary-dlog/priced/SingleStatement.lean}{fixed-exponent statement} were consulted. The single-tape machine is quantified before all inputs; the fixed-exponent version is $(|w|+2)^{2^{2^{1139}}}$. Section 29 lists the two-pass interpolation of Section 2 among the dependencies of the main proof. The surface argument in Section 24 is not within the verification scope of that statement. Section 29 gives multitape time $\widetilde O(n^{14})$ and space $\widetilde O(n^9)$ as separate paper proofs.

\href{https://hexagonmath.org/pdf/2612.01549v1}{Ganz, Theorem 9.1} gives reductions in both directions between witness construction under arbitrarily many determinant constraints and binary exponential root extraction. If both manuscripts are accepted, using the primitive element $\gamma$ of Corollary 11.2 of \urlz{}, one only needs to solve $D x=\log_\gamma a\bmod(2^n-1)$ and output $\gamma^x$, directly giving that witness algorithm.
\end{document}